\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A maximum principle for local Gowers averages of multiplicative functions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\UU}{\mathcal U}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}
\newcommand{\FF}{\mathcal F}
\newcommand{\conj}{\mathcal C}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\avlim}{\lim_{\UU}}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator*{\esssup}{ess\,sup}
\DeclareMathOperator{\supp}{supp}
\begin{document}
\begin{center}
{\LARGE\bfseries A maximum principle for local Gowers averages\\[3pt]
of multiplicative functions\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
How much of a large local Gowers average survives when both the
integers and the intervals on which we test them grow? For bounded
multiplicative functions we show that the mean of the local cube
moment on a distant logarithmic interval converges to the supremum
over all fixed positions and positive length exponents. The same
holds for the mean excess above any threshold. Together these
limits determine a probability law for the local norms. We give
a finite oscillation estimate which controls all intermediate
intervals at once. Even choosing the interval after observing
the function gives the same asymptotic moments in mean square
in the stated range. We extend the prime dilation argument of
CaptainSude to prescribed tests and compare ordinary interval cubes
by adding a smaller cube to a larger one. A varying Archimedean
character shows the sharp range of length exponents. The sequence
limit precedes the limit in the displacement.
\end{abstract}

\section{How far can a local average travel?}\label{intro}
Take positive numbers $X,B\to\infty$ along a sequence, with
$\log B=o(\log X)$. Measure position by $u=\log(n/X)/\log B$ and
length by $s$ when the interval has length $\lfloor B^s\rfloor$.
Multiplication by a prime near $B^y$ moves position from $u$ to $u+y$.
It takes consecutive integers to a grid whose span has length
exponent $s+y$. Does the sparse grid tell us anything about the full
interval at the new position?

For the Liouville function $\lambda$, every value on the grid is
known from the original interval, since $\lambda(pn)=-\lambda(n)$.
There is no general reason for one residue class to represent an
interval. We shall use many primes and retain the numerical value of
a local average in the comparison. The conclusion will hold for any
sequence of multiplicative functions $f=f_X\colon\N\to\C$ with
$|f|\le1$. Here multiplicativity only concerns coprime arguments.

\subsect{The average}
Fix $r\ge1$ and write $m=2^r$, $[H]=\{1,\ldots,H\}$.
For a bounded function $g$ we use the local cube moment
\[
 V_H(g;n)=\|g\|_{U^r(n+[H])}^m
   =\E_{(a,d)\in\mathcal P_H}
       \prod_{\omega\in\{0,1\}^r}\conj^{|\omega|}
                  g(n+a+\omega\cdot d),
\]
where $\conj$ is conjugation and $\mathcal P_H$ consists of
$(a,d)\in\Z\times\Z^r$ with $a+\omega\cdot d\in[H]$ at every
vertex. All such tuples have the same weight. In particular
$V_H(f;n)\in[0,1]$. At $r=1$ it is the squared absolute mean.
At $r=3$ we average an eightfold product. A large value of this
moment on just some of the windows will be enough for the comparison.

To distinguish a few large values from many moderate ones, take
$\Phi_\tau(z)=(z-\tau)_+$ for $0\le\tau\le1$. On a bounded interval
$I$ of positive length set
\begin{equation}\label{base}
 E_{s,X}(f;I)=\sum_{u(n)\in I}
       \frac{\Phi_\tau(V_{\lfloor B^s\rfloor}(f;n))}{n\log B},
 \qquad u(n)=\frac{\log(n/X)}{\log B}.
\end{equation}
We suppress the threshold while it is fixed. At $\tau=0$ this
is the integral of the moment itself.

Pass to any subsequence along which \eqref{base} converges
for all positive rational $s$, rational thresholds and intervals
with rational endpoints. Such subsequences exist by diagonal
selection. Write $E_s(I)$ for the limits. They extend to all
thresholds and real endpoints by the Lipschitz bound in $\tau$
and the mass bound $|I|$. For each positive rational $s$ the limits
define a measure with density $e_s(u)\in[0,1]$. Put
\[
 M=\sup_{s,I}\frac{E_s(I)}{|I|}.
\]
The supremum uses positive rational $s$.
One can also restrict to rational endpoints.
When comparing several thresholds we write $M_\tau$ for $M$.

\begin{thm}[Maximum on longer intervals]\label{max}
For every $A>1$, $0<\theta\le1$ and $0\le\tau\le1$,
\begin{equation}\label{constant}
 \lim_{R\to\infty}\ \limsup_{X\to\infty}
 \left|\frac{E_{\theta R,X}(f;(R,AR])}{(A-1)R}-M\right|=0 .
\end{equation}
The inner limit superior is along the selected subsequence. For
$\theta>1$ the corresponding lower limit of the normalised
averages is at least $(A-\theta)_+M/(A-1)$. This factor is best
possible.
\end{thm}

For instance, take $A=2$ and $\theta=1$. If $E_s((-1,0])=\delta$
at any fixed positive rational exponent, the average on
$(XB^R,XB^{2R}]$ at length $\lfloor B^R\rfloor$ tends in this order
of limits to a number at least $\delta$. No proportion of $\delta$
is lost. The supremum over the original intervals may be greater
than $\delta$.

For an integer interval $J=a+[L]$ write $V(f;J)=V_L(f;a)$.
A choice of $J$ near $n$ will allow
$\operatorname{dist}(n,J)=\min_{j\in J}|n-j|\le |J|$.

\begin{cor}[A limit law and simultaneous agreement]\label{law}
There is a probability measure $\pi$ on $[0,1]$ characterised by
\[
 \int (z-\tau)_+\,d\pi(z)=M_\tau\qquad (0\le\tau\le1).
\]
Sample $n$ on $(XB^R,XB^{AR}]$ with probability proportional to
$1/n$. For each $0<\theta\le1$, $V_{\lfloor B^{\theta R}\rfloor}(f;n)$
has limiting law $\pi$ in the order of \eqref{constant}, in the
sense of continuous tests. More precisely, for each fixed $s>0$,
\begin{equation}\label{agreement}
 \lim_{R\to\infty}\limsup_{X\to\infty}
 \E_n\sup_{\substack{\lfloor B^s\rfloor\le |J|\le B^R\\
                 \operatorname{dist}(n,J)\le |J|}}
 |V(f;J)-V_{\lfloor B^R\rfloor}(f;n)|^2=0 .
\end{equation}
The supremum is over integer intervals and is inside the mean.
\end{cor}

Thus one can choose both ends separately at each integer, even
after observing all the values of $f$. In particular two prescribed
lengths in the range give moments that agree in mean square.

This is an assertion about a law on one chosen subsequence. The
law may depend on the input, the base and the subsequence. The
maximum property says that every distribution obtained at a fixed
interval and a rational exponent lies below $\pi$ in increasing
convex order. Indeed, continuous increasing convex functions are
uniform limits of constants plus positive combinations of the
$\Phi_\tau$.

\subsect{A more precise limit}
A grid preserves the difference $s-u$. To keep that quantity in
view, for $k\in\R$ put
\begin{align}
 e^+(u,k)&=\sup_{\substack{q\in\Q,\ q>0\\ q>u+k}}e_q(u),
 & M(k)&=\esssup_{u\in\R}e^+(u,k).\label{profile}
\end{align}
All densities may be chosen off one null set, and $e_q$ is
nonincreasing in $q$ there. Thus $e^+$ takes the limit from lengths
just above the prescribed exponent, with a lower endpoint of zero.
Equivalently,
\begin{equation}\label{sup}
 M(k)=\sup_{\substack{s>0,\ s\in\Q,\ I\\s>\sup I+k}}\frac{E_s(I)}{|I|}.
\end{equation}
Indeed, for each fixed $s$ use intervals in the open half-line
$u<s-k$ and apply differentiation. In particular $M(k)$ is
nonincreasing and right continuous, with limit $M$ at $-\infty$.

\begin{thm}[Fixed difference between the exponents]\label{moving}
For every real $k$ and $A>1$,
\begin{equation}\label{ray}
 \lim_{R\to\infty}\frac1{(A-1)R}\int_R^{AR} e^+(u,k)\,du=M(k).
\end{equation}
At each continuity point of $M(k)$ one may instead compute the
average in \eqref{base} on $(R,AR]$ with the varying length
$H(n)=\lfloor n B^k/X\rfloor$. With the normalisation and order of
limits of \eqref{constant}, its limit is $M(k)$.
\end{thm}

There is also a version of \eqref{agreement} in which the longest
interval grows with $n$. Write $M_0(k)$ for \eqref{profile} with
$\tau=0$ and $M_0$ for its limit at $-\infty$.

\begin{cor}\label{adaptive}
For fixed $K\in\R$ and $s>0$, with $n$ sampled as in
Corollary~\ref{law},
\begin{equation}\label{adapt-e}
 \limsup_{R\to\infty}\limsup_{X\to\infty}\E_n
 \sup_{\substack{\lfloor B^s\rfloor\le |J|\le n/(XB^K)\\
               \operatorname{dist}(n,J)\le |J|}}
 |V(f;J)-V_{\lfloor B^R\rfloor}(f;n)|^2
 \ll_r M_0-M_0(2-K).
\end{equation}
In particular the left side tends to zero as $K\to\infty$.
\end{cor}

\subsection{An example with a sharp change in length}\label{example}
Let $c>0$ and take $f_X(n)=n^{i(X/B^c)^r}$. On $u\ge0$ one has,
almost everywhere for each fixed rational $s>0$,
\begin{equation}\label{twist}
 e_s(u)=(1-\tau)\ind_{\{s<u+c\}} .
\end{equation}
To see this, expand $\log(n+t)$ about $n$. In the alternating sum
over vertices all terms of degree less than $r$ cancel. The phase
in radians of the cube product is
\[
 -(r-1)!\, B^{-r(u+c)}\prod_{j=1}^r d_j
     +O_r\big(B^{(r+1)s-r c}/X\big).
\]
The error tends to zero on $u\ge0$. The product tends uniformly
to one on compact subintervals of $s<u+c$. When $u+c<s$ and
$(r-1)s<r(u+c)$, replace the mean over $\mathcal P_H$,
$H=\lfloor B^s\rfloor$, by the normalised integral over the
corresponding real polytope dilated by $1/H$. The error is
$O_r(H^{-1}+H^{r-1}B^{-r(u+c)})$ by boundary volume and a first
derivative bound. The integral tends to zero by integration in
$d_1/H$ and dominated convergence, since
$H^r B^{-r(u+c)}\to\infty$. These estimates are uniform on compact
subintervals of the strict inequalities. For $s>u+c$ one can first
use a smaller rational exponent satisfying both inequalities and
then apply the monotonicity of Section~\ref{smooth}. This proves
\eqref{twist}.

Thus $M=1-\tau$, and the proportion of $(R,AR]$ on which
$\theta R<u+c$ tends to $(A-\theta)_+/(A-1)$ for $\theta>1$.
For irrational exponents use rational upper and lower bounds arbitrarily
close to $\theta R$ at each fixed $R$. This proves the sharpness
assertion. By \eqref{ray}, $M(k)=1-\tau$ for $k<c$ and $M(k)=0$
for $k\ge c$. The convention in \eqref{profile} matters at the jump.

\subsection{Relation to earlier work}
Frantzikinakis and Host \cite[Theorem 2.5]{FH} obtain global
Gowers uniformity of a fixed aperiodic multiplicative function.
For a product on affine forms, Wu and Peng
\cite[Theorem 1 and Section 3.5]{WP} study a moving test at each
cutoff and discuss the difficulty of localising that argument.
The difference in normalisation is important. A small correlation
relative to the full cutoff on every subinterval need not give
small local correlations when the test can change on each of many
short intervals.

Local uniformity enters the study of multiplicative correlations
in Tao \cite[Theorem 1.8]{Tao} and
Matom\"aki, Radziwi\l\l, Tao, Ter\"av\"ainen and Ziegler
\cite[Theorem 1.5 and Proposition 1.7]{MRTTZ}.
The latter proposition identifies the relevance of the lengths
$(\log X)^\eta$ for each fixed $\eta>0$. At the level of linear
phases, Walsh \cite[Theorem 1.1]{Walsh} under the generalised
Riemann hypothesis, and Pilatte \cite[Theorem 1.2]{Pilatte}
unconditionally in a different range, give estimates on almost
all short intervals. The question here concerns the sizes of
the moments at two scales even when neither tends to zero.

For comparison, cubic ergodic averages in
\cite[Theorem 1.1]{DS} have a fixed origin and average the
increments in a box. Their norm-variation estimate uses a common
list of lengths. In Proposition~\ref{osc} the origin is averaged
with the other cube variables and the choice of interval can depend
on the point. The estimate uses the difference of two mean moments.

The direct starting point of this paper is the manuscript posted by
CaptainSude \cite{CS}. Its Proposition 1.3 proposes a transfer of
vanishing for $\lambda$ from lengths beyond all fixed powers of
$\log X$ to each such power on a logarithmic window. The argument
in \cite[Sections 3--7 and Appendix A]{CS} introduces the position
variable, the spaces of local tests, paired multiplication and division
operators, lifts, backward uniqueness and a second Hilbert space for
pairing with $\lambda$. We give the arguments we need, including
these steps, so that no assertion about Chowla or short intervals
from that manuscript has to be assumed.

Two changes give the maximum principle. First we need the return of
the correlation for a prescribed test. Commuting the operators in
both directions allows us to discard the common low spectral part of
that test. Then we choose a test that supports the convex functional
\eqref{base} at $f$ and compare with grids of their actual lengths.
Adding a short cube to a long one keeps the comparison constant
equal to one. Keeping track of its deficit gives
Proposition~\ref{osc}, which bounds simultaneous oscillation on
all intermediate intervals for an arbitrary bounded array.
We also allow the scale $B$ and the multiplicative
function to vary with $X$.
Section~\ref{deduce} derives the theorems from the return identity.
Sections~\ref{lift}--\ref{return} establish that identity.
Section~\ref{scope} distinguishes the ranges of lengths in
two applications to Liouville.

\section{Adding a short cube to a long one}\label{smooth}
Fix a free ultrafilter $\UU$ on the selected sequence. In the proof we
use $\avlim$ to take all further limits in $X$. Since the rational
data in Section~\ref{intro} are already fixed, the conclusions about
those data will be independent of this choice.
Write $\mu(n)=1/(n\log B)$. In any bounded position interval, all
integers in use are $X^{1+o(1)}$. Translating a weighted sum there
by $O(B^C)$ for any fixed $C$ costs $o(1)$ against a bounded
function. This follows by adding the two end pieces and estimating
the change in $1/n$ on the overlap.

For a bounded array $g=g_X$ write $E_s(g;I)=\avlim E_{s,X}(g;I)$,
now for any real $s>0$. We use $E_s(g)$ without $I$ for the integral
over the entire position axis when $g$ has bounded position support.
For other integer lengths $H=H_X\le B^{O(1)}$ we specify the length
in words. We always use the notation $E_s(I)$ for the input $f$.
Write $\mathcal D_s(g;I)$ for $E_s(g;I)$ at threshold zero.

The interval Gowers--Cauchy--Schwarz inequality gives
\begin{equation}\label{gcs}
 \left|\E_{(a,d)\in\mathcal P_H}
       \prod_\omega\conj^{|\omega|}g_\omega(n+a+\omega\cdot d)\right|
 \le\prod_\omega V_H(g_\omega;n)^{1/m}.
\end{equation}
Indeed, pad all functions by zero on a cyclic group of order greater
than $10(r+1)H$ and apply the usual group inequality, obtained by
successive Cauchy--Schwarz in opposite faces. Divide by the group
cube moment of the interval indicator. There is no wrap in the
affine relations between vertices, and the same count appears on
both sides. This includes $r=1$, for which the two vertices are
independent. In particular $V_H^{1/m}$ and $\mathcal D_s^{1/m}$
are seminorms, and $\Phi_\tau(V_H)$ is convex in the input.

\begin{lem}\label{energy}
Let $\nu_H$ be the distribution of a uniformly chosen vertex of a
uniform cube of $\mathcal P_H$. For $1\le L\le H$ and $|g|\le1$,
\begin{equation}\label{add}
 V_H(g;n)\le\sum_{j=1}^H\nu_H(j)V_L(g;n+j)+O_r(L/H).
\end{equation}
The same holds after applying $\Phi_\tau$ to each moment.
Consequently replacing length $H$ by $L=o(H)$ increases the
limiting average or leaves it unchanged.
\end{lem}
\begin{proof}
A translate of $\mathcal P_H$ by any point of $\mathcal P_L$
changes the set by $O_r(LH^r)$ points. Indeed a vertex must be
within $L$ of a boundary, and specifying its value leaves
$O_r(H^r)$ choices. The count $|\mathcal P_H|$ is
$c_r H^{r+1}+O_r(H^r)$ with $c_r>0$, by comparing unit boxes
with the polytope after rescaling. Thus one may add an independent
uniform cube of $\mathcal P_L$ to the large cube for a cost
$O_r(L/H)$. For the large cube fixed, apply \eqref{gcs} on
$\mathcal P_L$ to the translates $g(\cdot+a+\omega\cdot d)$.
The geometric mean of their moments is at most the arithmetic
mean. Averaging the latter gives \eqref{add}. Apply monotonicity,
the Lipschitz bound and Jensen for $\Phi_\tau$. For the last
assertion average in $n$ and use the translation estimate.
\end{proof}

This proves the claimed monotonicity of $e_s$ by a countable
choice of exponents and intervals. We will also use the comparison
for varying length. For fixed $R$ with $R+k>0$, let
$H(n)=\lfloor nB^k/X\rfloor$ on $(R,AR]$. On a fixed position
interval $J\subset(R,AR]$, suppose that
$0<s_1<\inf J+k$ and $s_2>\sup J+k$. The lower and upper
limits of the sum with length $H(n)$ on $J$ lie between
$E_{s_2}(J)$ and $E_{s_1}(J)$ when these exponents are rational.
Indeed subdivide into intervals of ratio $1+\eta$ for a fixed
small $\eta>0$. Freeze the length at the left endpoint of each
piece. The total error is $O_r(\eta|J|)+o(1)$ by counting boundary
cubes. Apply Lemma~\ref{energy} on each piece. The ratios of the
shorter to the longer lengths tend uniformly to zero in both
comparisons. There are $O_{R,A,\eta}(\log B)$ pieces and all
boundary shifts are $X^{o(1)}$, so the total boundary error tends
to zero. Let $\eta\downarrow0$.

\subsection{The cost of choosing the interval}\label{choose}
The following finite estimate concerns an arbitrary function on the
integers. It explains why one need not fix a short interval before
seeing its values. For an interval $J=a+[L]$ let
$V(g;J)=V_L(g;a)$ and write
\[
  \nu_J W=\sum_{t=1}^L\nu_L(t)W(a+t).
\]
By changing the signs of appropriate increments, the origin vertex
of a uniform cube has distribution $\nu_L$ as well.

\begin{prop}[Oscillation inside an interval]\label{osc}
Suppose $|g|\le1$ on $\Z$, $1\le l\le L_0\le L_1\le H$ are
integers, $Z=V_H(g;0)$ and $W(x)=V_l(g;x)$. For $x\in[H]$
let $\mathcal J(x)$ consist of intervals $J\subset[H]$ with
$L_0\le |J|\le L_1$ and $\operatorname{dist}(x,J)\le |J|$.
For a constant $C_r$ depending only on $r$,
\begin{align}
 &\frac1H\sum_{x\in[H]}
 \left(|W(x)-Z|^2+
   \sup_{J\in\mathcal J(x)}|V(g;J)-W(x)|^2\right)\notag\\
 &\hspace{18mm}\le C_r\left(\nu_{[H]}W-Z\right)
       +C_r^2\left(\frac{l^2}{L_0^2}+\frac{L_1^2}{H^2}\right).
 \label{osc-est}
\end{align}
\end{prop}

\begin{proof}
We use constants depending only on $r$. Write
\[
 P(x,d)=\prod_{\omega}\conj^{|\omega|}g(x+\omega\cdot d),
 \qquad
 \Omega(x)=\{d\in\Z^r:(x,d)\in\mathcal P_H\}.
\]
For $x\in[H]$ one has $|\Omega(x)|\asymp_r H^r$, by taking all
increments small and directed towards the more distant end.
For $x,x'\in[H]$ and $h\in\Z^r$ with $\|h\|_\infty\le L\le H$,
\begin{equation}\label{fibres}
 |(\Omega(x)+h)\mathbin\triangle\Omega(x')|
   \ll_r (|x-x'|+L)H^{r-1}.
\end{equation}
Only the nonempty vertices matter in these conditions on $d$.
Each boundary strip has the asserted count by fixing all but
one increment with coefficient one. We also have
$\|\nu_L\|_\infty\ll_r L^{-1}$ and, extending by zero,
\begin{equation}\label{translate-nu}
 \sum_x|\nu_L(x+t)-\nu_L(x)|\ll_r |t|/L .
\end{equation}
Indeed translate the entire uniform cube by $t$ in its origin
coordinate and count boundary cubes.

\subsect{The deficit at each origin}
For $x\in[H]$ put
\[
 D(x)=\frac{1}{H^r}\sum_{d\in\Omega(x)}
 \left(\frac1m\sum_{\omega}W(x+\omega\cdot d)
   -\Re\E_{(t,h)\in\mathcal P_l} P(x+t,d+h)\right).
\]
Every summand is nonnegative by \eqref{gcs} and the
arithmetic--geometric mean inequality. The same translation count
as in Lemma~\ref{energy} gives
\begin{equation}\label{budget}
 0\le \overline D:=\frac1H\sum_{x\in[H]} D(x)
  =\frac{|\mathcal P_H|}{H^{r+1}}\left(\nu_{[H]}W-Z\right)
       +O_r(l/H).
\end{equation}
For $0\le w_i\le1$ the difference between their arithmetic and
geometric means is at least
\[
 \frac1m\sum_i w_i-\left(\frac1m\sum_i\sqrt{w_i}\right)^2
 \ge \frac1{4m^2}\sum_{i<j}(w_i-w_j)^2 .
\]
Apply this to the origin and first singleton among the vertices.
If $x'$ lies in the middle half of $[H]$ and $x$ is arbitrary,
then $x+d_1=x'$ is possible for $\gg_r H^{r-1}$ choices of the
other increments. Both points admit a common direction with room
for at least $H/8$ steps when $H$ is large. Bounded $H$ can be
covered by increasing the final constant. Therefore
\[
 \frac1{H^2}\sum_{x,x'\in[H]}|W(x)-W(x')|^2\ll_r\overline D,
\]
by first averaging with one point in the middle half and using
that point to compare any pair. Since $\nu_H(x)\ll_r 1/H$ and
$|\nu_{[H]}W-Z|\ll_r \overline D+l/H$ by \eqref{budget}, we get
\begin{equation}\label{var}
 \frac1H\sum_{x\in[H]} |W(x)-Z|^2\ll_r\overline D+l/H .
\end{equation}

\subsect{Testing a single interval}
For $J=a+[L]\subset[H]$, $l\le L$, put
$\Omega_*=\Omega(a+1)$ and $c_*=|\Omega_*|/H^r\gg_r1$.
We claim that
\begin{equation}\label{defect}
 |V(g;J)-\nu_J W|\ll_r \nu_J D+l/L+L/H.
\end{equation}
The upper bound for $V(g;J)$ follows from \eqref{add}. For
the other direction consider
\[
 T=\sum_{x\in J}\nu_L(x-a)\frac1{H^r}
                    \sum_{d\in\Omega_*}\Re P(x,d).
\]
In the definition of $\nu_J D$, replace $\Omega(x)$ by
$\Omega_*$ at cost $O_r(L/H)$ by \eqref{fibres}. The part containing
$P$ is then $T$ up to $O_r(l/L+l/H)$, by translating the
summation weights using \eqref{fibres} and \eqref{translate-nu}.
Hence, with
\[
 B_*=\frac{1}{mH^r}\sum_{d\in\Omega_*}\sum_{\omega\ne0}
               \sum_{x\in J}\nu_L(x-a)W(x+\omega\cdot d),
\]
we have
\[
 T=\frac{c_*}{m}\nu_J W+B_*-\nu_J D+O_r(l/L+L/H).
\]
On the other hand, sample $x=a+t$ as the origin of a uniform
cube $(t,h)$ in $\mathcal P_L$. Translating the increments by $h$
in the sum defining $T$ costs $O_r(L/H)$, even conditional on
$(t,h)$. Thus
\begin{align*}
 T&=\frac1{H^r}\sum_{d\in\Omega_*}
               \Re\E_{(t,h)\in\mathcal P_L}P(a+t,d+h)+O_r(L/H)\\
  &\le\frac{c_*}{m} V(g;J)+
   \frac1{mH^r}\sum_{d\in\Omega_*}\sum_{\omega\ne0}
                V_L(g;a+\omega\cdot d)+O_r(L/H)\\
  &\le\frac{c_*}{m} V(g;J)+B_*+O_r(l/L+L/H).
\end{align*}
The second line uses \eqref{gcs} on $\mathcal P_L$ and the
third uses \eqref{add} at every other vertex. The two occurrences
of $B_*$ agree exactly. Subtraction proves \eqref{defect}.

\subsect{Taking the supremum}
Extend $F=(D+|W-Z|)\ind_{[H]}$ by zero. By \eqref{defect} and
the upper bound on $\nu_L$, for every $J\in\mathcal J(x)$ we have
\[
 |V(g;J)-Z|\ll_r \mathcal M F(x)+l/L_0+L_1/H,
\]
where $\mathcal M$ takes the supremum of averages of $|F|$ over
integer intervals containing $x$. Indeed $J$ and $x$ lie in an
interval of length at most $2|J|$. Recall the elementary estimate
$\sum(\mathcal M F)^2\ll\sum F^2$. To see it, cover
$\{\mathcal M F>t\}$ by intervals of mean greater than $t$.
Select disjoint intervals in order of decreasing length. Their
threefold enlargements cover the set. On each selected interval
the part $F\ind_{F>t/2}$ has mean greater than $t/2$. This gives
a bound $6t^{-1}\sum_{F>t/2}F$ for the size of the set. Integrate
against $2t\,dt$. Since $0\le D\ll_r1$, the desired estimate
follows by \eqref{var}, \eqref{budget} and the triangle inequality,
using $2l/H\le (l/L_0)^2+(L_1/H)^2$ to absorb the boundary terms.
In increasing the constant, note that $\nu_{[H]}W-Z\ge-O_r(l/H)$
by \eqref{add}.
\end{proof}

\section{Local tests and their projections}\label{local}
We record the local uniformity facts used in the proof. Our notation
for the test spaces follows \cite[Section 3]{CS}. All inner products
are linear in their first argument.

\subsection{Interval norms and nilsequences}
For $r=1$ the tests are constants of modulus at most one.
The inverse and direct assertions below then follow from
$\|z\|_{U^1(J)}=|\E_J z|$. For $r\ge2$ we use nilsequences.
A test on $J$ is the restriction of $F(g(n)\Gamma)$, where $G/\Gamma$
is a compact nilmanifold, $G$ is connected and simply connected,
$g$ is a polynomial sequence for a filtration by connected rational subgroups
$G=G_0=G_1\supseteq\cdots\supseteq G_r=\{1\}$, and $F$ is Lipschitz
and bounded by one. Bounded complexity means that the filtered
nilmanifolds range over a fixed finite list with fixed metrics and
the Lipschitz constants have a common bound. The polynomial
coefficients are unrestricted. We use the conventions of
\cite[Sections 4--5 and Appendix B]{GTZ}.

We use the interval inverse theorem. For $|z|\le1$ and
$\|z\|_{U^r(J)}\ge\delta>0$ there is a test of complexity bounded
in terms of $r,\delta$ with absolute correlation at least
$c(r,\delta)>0$ on $J$. For $r\ge4$ this is
\cite[Conjecture 1.2 and Theorem 1.3]{GTZ}. For $r=3$ use
\cite[Theorem 12.8]{GTU}. Pad to a prime cyclic group of comparable
order. A cyclic shift in that theorem splits the interval into at
most two intervals on which the representatives are consecutive.
A subinterval cutoff is available to any fixed mean accuracy by
adjoining a circle coordinate of period the group order and smoothing
the two ends. The circle and Heisenberg factors in the theorem
have connected simply connected covering groups. For the skew
shift of \cite[Example 12.3]{GTU}, iterate the map
$(x,y)\mapsto(x+\alpha,y+\beta+mx)$ on the two-torus, with
$m\in\Z$ here denoting the shear. The resulting path is
\[
  \left(x+n\alpha,\ y+n\beta+nmx+m\alpha\binom n2\right).
\]
Use $\R^2/\Z^2$ with the degree-two filtration. The torus
identification is smooth and the fixed metrics are equivalent
up to a bounded factor. Products preserve the required bounds.
For $r=2$, Parseval and the Fourier formula for $U^2$
give the assertion with a linear character.

The direct bound we use, valid even for unbounded $z$, is
\begin{equation}\label{direct}
 \left|\E_J z\,\overline{F(g\Gamma)}\right|
 \le\eps \E_J|z|+C_{\eps}\|z\|_{U^r(J)} .
\end{equation}
The constant can depend on the complexity and on $r$.
Here and below intervals in applications tend to infinity.

\begin{proof}[Proof of \eqref{direct}]
The value at one vertex of a polynomial cube on this nilmanifold
is a continuous function of the other vertices. We recall the
argument from \cite[Section 3]{CS}. Identify vertices with subsets
of $[r]$. By the cube criterion of \cite[Theorem B.3]{GTZ}, the
configurations before passing to the quotient belong to the group
generated by upper faces with coefficient in $G_{|S|}$ on the
vertices containing $S$. Commuting two such factors gives a
factor on the face indexed by their union, in the required group
by the filtration. Hence one can collect the factors in order of
nondecreasing face index size. The image is compact. In this order
right multiplication by lattice face elements reduces each coefficient
to a compact domain modulo $\Gamma\cap G_{|S|}$ while preserving
the coefficients already reduced. If two configurations agree modulo
$\Gamma$ at all proper subsets, their pointwise quotient is
lattice-valued there. Reading off the coefficients in the same order
puts them all in the lattice since $G_r=\{1\}$. This determines the
last vertex. Compactness gives continuity. Reversing the increments
gives the assertion at the origin.

By Stone--Weierstrass approximate the conjugated observable there
within $\eps$ by a sum of products of continuous functions on the
other vertices. A finite net for the observables gives uniform
bounds. After translation let $J=[N]$. Use zero padding for $z$ on a
cyclic group of order between $10(r+1)N$ and $20(r+1)N$. Average each
increment against a nonnegative smooth weight supported in $(-N,N)$
obtained by rescaling a fixed bump and normalising it to have group
mean one. The cube is read at integer representatives on this
support, with the path evaluated outside $J$ as needed. Two finite
differences bound each Fourier coefficient of the weight by
$O_r((1+|j|)^{-2})$ for signed frequencies $j$. Split each frequency
of an increment between the origin and the corresponding singleton.
Linear modulation preserves $U^r$ for $r\ge2$. The group
Gowers--Cauchy--Schwarz inequality bounds each product by a constant
times the padded norm of $z$. Summing the coefficients and using the
bounded padding ratio proves \eqref{direct}.
\end{proof}

\subsection{The Hilbert space}
Start with uniformly bounded arrays of bounded position support and
the inner product
\[
 \ip{g}{h}=\avlim\sum_n\mu(n)g_X(n)\overline{h_X(n)}.
\]
Quotient by vectors of norm zero and complete to obtain $\HH$.
On each fixed position interval this is an $L^2$ space. For example,
after normalising the mass, take the joint distribution of all
bounded arrays by evaluating continuous cylinder functions on the
product of their compact ranges. Cylinder functions are dense in
the continuous functions and hence in $L^2$. A bounded vector can
be represented by uniformly bounded arrays by clipping and diagonal
selection. Operations on bounded intervals are compatible under
restriction. Position has Lebesgue measure in the limit.

Tile the integers starting at $1$ in intervals of length
$\lfloor B^v\rfloor$. On a bounded position interval, let $W_v$ be
the closed linear span of arrays which are tests on these tiles,
with one complexity bound for an array. Paths and observables may
change from tile to tile. Use the same notation on the whole line
by taking the closed span over bounded intervals.
The projections $P_v$ onto $W_v$ commute with position restrictions.
Indeed an endpoint affects at most one tile. Products, conjugation
and clipping are available on product nilmanifolds, so locally
$P_v$ is conditional expectation on the factor generated by these
tests. In particular it preserves the unit ball of $L^\infty$.
Restricting tests to shorter tiles and discarding boundary crossings
shows $W_w\subset W_v$ for $w>v$. Write
\[
 W_{v-}=\bigcap_{0<a<v}W_a,\qquad P_{v-}=\lim_{a\uparrow v}P_a
 \quad\text{in the strong operator topology}.
\]

\begin{lem}\label{null}
If a bounded vector $g$ of bounded position support is orthogonal to
$W_v$, then
\begin{equation}\label{null-e}
 \mathcal N_v(g)^m:=
 \avlim\sum_{J\ \mathrm{at}\ v}\mu(J)\|g_X\|_{U^r(J)}^m=0 .
\end{equation}
For $s>v$ we have $\mathcal D_s(g)=0$. Consequently a bounded
vector $h$ of bounded position support that satisfies
$|\ip{g}{h}|\le C\mathcal D_s(g;I)^{1/m}$ for all such bounded
inputs $g$ belongs to $W_{s-}$.
\end{lem}
\begin{proof}
Uniform and normalised harmonic weights on a tile agree up to a
uniform relative $o(1)$. The marginal density at each cube vertex
is $O_r(1/|J|)$ on $J$. This ensures that \eqref{null-e} depends
only on the vector and gives $\mathcal N_v(g)\ll_r\|g\|_m$,
also for $L^m$ arrays by completion. If the norm is positive,
the inverse theorem chooses correlated tests separately on a
positive mass of tiles, with a common complexity bound. Rotating
their phases and using zero elsewhere contradicts orthogonality.

For the second assertion put $L=\lfloor B^v\rfloor$ and
$H=\lfloor B^s\rfloor$. Split the $H$-interval beginning at $n+1$
into complete $L$-tiles and two end pieces. Cubes meeting an end
piece cost $O_r(L/H)$ by the vertex marginal bound. For the other
cubes fix the tile of the origin. There are $O_r((H/L)^r)$ choices
for the singleton tiles, determining the remaining tiles up to
$O_r(1)$ choices. For a fixed tuple of tiles the unnormalised sum
of cube products is bounded by
\[
 C_r L^{r+1}\prod_{\omega}\|g_X\|_{U^r(J_\omega)}.
\]
Indeed translate the origin and singleton variables by the starts
of their tiles, so that each other vertex has a fixed offset of
size $O_r(L)$ when the tuple is feasible. Pad in a cyclic group
of sufficiently large order comparable to $L$. There is no wrap,
and the fixed offsets can be absorbed as translations of the
vertex functions. Apply Gowers--Cauchy--Schwarz. Bound every factor
but the origin by $\|g\|_\infty$, sum the choices and divide by
$|\mathcal P_H|$. We obtain, for $|g|\le1$,
\begin{equation}\label{tilebound}
 V_H(g_X;n)\ll_r \frac LH+
      \frac LH\sum_{J\ \mathrm{complete\ in}\ n+[H]}
                                \|g_X\|_{U^r(J)} .
\end{equation}
On averaging, a complete tile occurs at most $H$ times with
weights comparable to $\mu(J)/L$. Thus the bound tends to zero
by \eqref{null-e}. General bounded inputs follow by scaling.
For the last assertion truncate an arbitrary vector in $W_v^\perp$
on the relevant support and apply $1-P_v$ to the truncations.
The bounded approximants give $h\in W_v$ for every $v<s$.
\end{proof}

\section{A grid estimate with a power gap}\label{grids}
For the transfer we need to sample an entire cube on a subgrid with
one prime modulus. In our applications the side of each box is
at least a fixed power greater than one of that modulus. We give a
finite-difference proof of the scalar step in this range. The
prime-grid lemma of \cite[Appendix A]{CS} treats the wider range in
which the ratio of the two lengths merely tends to infinity.

\begin{lem}\label{scalar}
Let $j$ be a fixed positive integer and $\delta,c>0$. Suppose
$P\to\infty$, $0<\eps\le P^{-\delta}$ and
$\|p^j\xi\|_{\R/\Z}\le\eps$ for at least $cP/\log P$ primes in
$(P,2P]$. Then $\|\xi\|_{\R/\Z}\le\eps P^{-j}$ for all sufficiently
large $P$, uniformly in the real number $\xi$.
\end{lem}
\begin{proof}
Write $L=\log P$. We claim that for every positive integer
$d\le P/L^C$, with $C$ large enough depending on $j,c$, some
$q_d\le L^{C'}$ satisfies
\[
  \|q_d d^j\xi\|_{\R/\Z}\le 2^j\eps ,
\]
where $C'$ depends only on $j,c$. To see this, start with the good
primes and the polynomial $Q(n)=\xi n^j$. Given a set of size
$M\ge P/L^a$ in $(P,2P]$, order the points in each residue
class modulo $d$. There are at least $M-d$ consecutive gaps.
The sum of their lengths in units of $d$ is at most $P$. If
$d\le M/4$, at least $M/2$ of the gaps have length at most
$4P/M$ in these units. Some gap $td$ occurs at least $M^2/(8P)$
times. Retain the lower endpoints and replace $Q(n)$ by
$Q(n+td)-Q(n)$. The distance bound doubles. Starting with $a=2$
and replacing $a$ by $2a+1$ at each step suffices for large $P$.
Choose $C$ larger than all the resulting exponents by two.
After $j$ steps the constant is $j!d^j\xi$ times the product of
the $j$ small integers $t$. This proves the claim.

Apply it at powers of two $d$. Approximate $d^j\xi$ modulo one
by a rational $b_d$ of denominator at most $L^{C'}$ and error at
most $2^j\eps$. The rationals $b_{2d}$ and $2^j b_d$ agree modulo
one, since any nonzero distance is at least $L^{-2C'}$.
Moreover the signed errors multiply by exactly $2^j$, as their
difference after this scaling is an integer of modulus less than
one. The last power of two gives
\[
 \|\xi-b_1\|_{\R/\Z}\ll_j \eps L^{Cj} P^{-j}.
\]
At a good prime $p$ the rational $p^j b_1$ is within
$O_j(\eps L^{Cj})$ of an integer. It is an integer, and $p$ is
coprime to its original denominator. Thus $b_1=0$ modulo one.
There is now no wrap in $p^j(\xi-b_1)$ using the small representative.
One good prime gives the stated bound.
\end{proof}

\begin{lem}[Sampling a box]\label{grid}
Let $P\to\infty$, $L\ge P^{1+\delta}$ for fixed $\delta>0$.
On a translate of $[L]^d$ let $F(g(x)\Gamma)$ be a bounded-complexity
polynomial nilsequence of fixed bounded degree, chosen before the
prime. For all but $o(P/\log P)$ primes $p\in(P,2P]$, the mean on
each residue grid $x\equiv a\bmod p$ differs from the full mean by
at most a prescribed $\eps>0$. The exceptional count is uniform in
the sequence. One may insert a bounded number of affine half-space
indicators, using denominators before the cuts.
\end{lem}

\begin{proof}
We first omit the cuts. Translate the box and argue by induction on
the dimension of the nilmanifold. The zero-dimensional case is
immediate. We use the equal-side quantitative Leibman theorem
\cite[Theorem 8.6]{GT} with \cite[Section 3]{GTe}. In fixed rational
coordinates, failure of equidistribution by a fixed amount gives a
nonzero horizontal character of bounded size. For its real lift
$\chi$, the polynomial $\chi(g(x))=\sum_\nu c_\nu x^\nu$ has
$\|c_\nu\|_{\R/\Z}\ll L^{-|\nu|}$ for $|\nu|\ge1$, after multiplying
the character by a bounded factorial to pass from binomial to
ordinary coefficients. The theorem applies with a fixed sufficiently
small discrepancy parameter so that the given rational bases are
admissible. One can use bounded ordinary logarithmic degree $D$
throughout the induction. In that case the filtration with lower
central level $\lceil i/D\rceil$ at $i\ge1$ suffices, since a
bracket of length $l$ has coordinate degree at most $lD$ by the
finite Baker--Campbell--Hausdorff formula and the Taylor criterion
of \cite[Appendix B]{GTZ}.

Along any counterexample either the full mean differs from Haar
by at least $\eps/2$, or a positive proportion of the primes
give such a discrepancy on some grid. In the first case we have
the preceding character estimate. In the second, parameterise each
bad grid by $x=py+a$, $|a_i|\le p$, trimming a boundary of relative
size $O_d(P/L)$ to get equal sides. Decreasing the discrepancy
threshold a little, the same character works for $\gg P/\log P$
primes by finiteness. Now the bounds for coefficients in $y$
are $O((P/L)^{|\nu|})$. Descend in total degree. Terms from
higher degrees contribute integers up to $O((P/L)^{|\nu|})$,
by the estimates already obtained for $c_{\nu'}$ and $|a_i|\le p$.
The remaining coefficient is $p^{|\nu|}c_\nu$.
Lemma~\ref{scalar}, with a slightly smaller power gap to absorb
constants, gives the original full-box estimates.

Write $\chi(g)=U+V$, where $V$ has integer coefficients and
the coefficients of $U$ are $O(L^{-|\nu|})$, including a bounded
constant term. Let $\chi(\Gamma)=q\Z$ and choose $\gamma\in\Gamma$
with $\chi(\gamma)=q>0$. We may fix these data by subselection.
The polynomial
\[
  h(x)=\gamma^{-U(x)/q}\,g(x)\,\gamma^{-V(x)/q}
\]
takes values in the connected rational subgroup $\ker\chi$ of
smaller dimension. Real powers are along the one-parameter group.
On a residue class modulo $q$ the right factor $\gamma^{V(x)/q}$
in the reconstruction of $g$ has a fixed representative $z$ modulo
$\Gamma$. Write $h(x)z=z(z^{-1}h(x)z)$ and use the subgroup
$z^{-1}(\ker\chi)z$ with its lattice. All such representatives
can be taken rational. The standard rational subgroup and coordinate
facts used here are recalled in \cite[Appendix A]{GT}.

Freeze the left factor $\gamma^{U/q}$ on a fine mesh of equal boxes.
Its variation is bounded by a constant times the relative mesh
size. The resulting observables have bounded Lipschitz norms by
compactness. On each mesh box and residue class use induction after
an affine change of variables. There are finitely many pieces and
their relative grid counts agree with the full proportions up to
$o(1)$, since $P/L\to0$ and $p\nmid q$. Rounding boxes to equal
sides incurs the same type of error, and the power gap may be
decreased slightly. This proves the assertion. The same mesh
argument handles affine cuts. For a mesh with $K$ subdivisions per
axis each nontrivial boundary meets $O_d(K^{d-1})$ boxes by
projecting away a coordinate with largest normal coefficient.
First fix $K$, then let it tend to infinity.
\end{proof}

\subsection{Two applications to cubes}
A band $C=(\alpha,\beta]$, $0<\alpha<\beta$, will mean the primes
$B^\alpha<p\le B^\beta$. Write
\[
 z_C=\sum_{p\in C}p^{-1},\qquad Z_C=\log(\beta/\alpha),\qquad
 \E_{p\in C}a_p=z_C^{-1}\sum_{p\in C}a_p/p .
\]
Thus $z_C\to Z_C$ by Mertens' theorem. In expressions before the
sequence limit we use $z_C$, including in adjoints. Write
$N_C(n)=\sum_{p\in C}\ind_{p\mid n}$.
On any fixed bounded position interval, all moments of $N_C$ are
bounded for fixed $C$. Indeed, expand a moment and count the
multiples of the product of the distinct primes. The error in
each count is $X^{-1+o(1)}$ by partial summation, and there are
$X^{o(1)}$ summands. We will determine the joint law in
Section~\ref{operations}.

\begin{lem}\label{sample}
Let $g\in W_v$ be bounded and of bounded position support, and
$\beta<v$.
\begin{enumerate}
\item For $w\ge v$ and $J/p=\{n:pn\in J\}$,
\begin{equation}\label{sampletile}
 \avlim \E_{p\in C}\sum_{J\ \mathrm{at}\ w}\mu(J)
 \left|\,\|g_X(p\,\cdot)\|_{U^r(J/p)}^m-\|g_X\|_{U^r(J)}^m\,\right|=0 .
\end{equation}
\item Suppose $s+\alpha>v$, $H=\lfloor B^s\rfloor$ and $|g|\le1$.
For any continuous $\Phi\colon[0,1]\to\R$ with $\Phi(0)=0$,
the two expressions below have a difference whose absolute value
tends to zero in mean over $p\in C$ along $\UU$.
\begin{equation}\label{samplesmooth}
 \sum_n\mu(n)\Phi\big(V_H(g_X(p\,\cdot);n)\big),
 \qquad
 \sum_l\mu(l)\Phi\big(V_{pH}(g_X;l)\big).
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
Start with a bounded test array. Split the band into dyadic prime
intervals. Incomplete end intervals have total reciprocal mass
$o(1)$. For \eqref{sampletile}, partition the $r+1$ cube variables
into boxes of side $\lfloor B^v\rfloor$. The region defined by all
vertices lying in $J$ lies in a union of boxes of total volume
$O_r(|J|^{r+1})$. On each box a vertex meets $O_r(1)$ input tiles.
After a bounded number of linear cuts the integrand is a polynomial
nilsequence of bounded complexity. Apply Lemma~\ref{grid}, with
a fixed power gap since $\beta<v$, and average over primes on each
box before summing the errors. Restricting the origin and all
increments to multiples of $p$ gives precisely the cubes on $J/p$.
The number of cubes on any interval of length $L$ is
$c_rL^{r+1}+O_r(L^r)$, $c_r>0$, by comparing unit boxes with the
fixed polytope after rescaling. This accounts for both normalisations.

For \eqref{samplesmooth} first take $\Phi(z)=z^j$ with
$j\ge1$ an integer. In the second sum expand $j$ independent
cubes relative to the same starting point $l$. The dimension is
$D=1+j(r+1)$. Restrict $l$ and every cube variable to multiples
of $p$, multiplying by $p^D$. The result agrees with the first
sum up to $o(1)$ since $p\mu(pn)=\mu(n)$ and
\[
  \frac{p^{r+1}|\mathcal P_H|}{|\mathcal P_{pH}|}=1+O_r(1/H).
\]
The ranges vary with $p$. Subdivide each dyadic interval first into
intervals of ratio at most $1+\eta$. In each use a common cube
range $\mathcal P_{p_0H}$, where $p_0$ is an integer at its
lower end. This changes normalised means by $O_{r,j}(\eta+1/H)$
before and after restriction, by the boundary count in
Lemma~\ref{energy}, applied also on the grid. The side dominates
$B^v$ by a fixed power. Use boxes at $v$ as before, freezing the
harmonic weight on each box in the $l$ variable. We can confine
$l$ to a fixed enlargement of the bounded position support, since
moving the start by at most $pH$ costs $o(1)$ in position. Each
small box has relative grid count $p^{-D}(1+O_D(p/B^v))$ before
cuts. Thus the prefactor is cancelled with no fixed loss. For each
of the boundedly many subintervals use the exceptional count from
the whole dyadic interval. The weighted sum of errors is $o(1)$
at fixed $\eta$, then let $\eta\downarrow0$.

For a general bounded $g$ approximate by bounded test arrays on a
common bounded support. Each unrestricted vertex error is bounded
in mean by a constant times the $L^1$ error there. In a restricted
cube the corresponding bound, after averaging in $p$, is a constant
times the limiting integral of $|g-\widetilde g|N_C/Z_C$.
For the first part use the marginal bound on $J/p$, and for the
second translate the origin in the first sum of \eqref{samplesmooth}
by the offset of the vertex in question, after expanding each
fixed power. Cauchy--Schwarz and the second moment of $N_C$
complete the passage. This step uses a band of fixed positive
reciprocal mass. Finally approximate $\Phi$ uniformly by polynomials
with zero constant term. The sums are over a bounded mass for the
fixed band, so this gives the assertion.
\end{proof}

\section{Dilation operators}\label{operations}
We need the interaction of projections with prime dilations.
The results of this section are versions of the corresponding
lemmas of \cite[Sections 3--4]{CS}. Fix arbitrary complex phases
$\sigma_p$ of modulus one, possibly depending on $X$. Their
relation to the input $f$ will enter only in Section~\ref{lift}. Put
\begin{equation}\label{operators}
 T_C g(n)=\E_{p\in C}\overline{\sigma_p}g(pn),\qquad
 S_C g(n)=\frac{1}{z_C}\sum_{\substack{p\in C\\p\mid n}}\sigma_p g(n/p).
\end{equation}
For bounded inputs of bounded support they are adjoint by substitution.
The corresponding shifts of position support are
$I-[\alpha,\beta]$ and $I+[\alpha,\beta]$.

\subsection{Independence of counts and tests}
\begin{lem}\label{ind}
On each fixed position interval of positive length, with normalised
mass, the counts in finitely many disjoint bands are independent
Poisson variables of means $Z_C$ in the limit. Their shifts by
distinct integers give independent copies. The count process is
independent of each $W_v$, $v>0$.
\end{lem}
\begin{proof}
Expand joint falling factorial moments. A prime cannot divide two
distinct fixed translates for all sufficiently large $X$.
For distinct primes use the Chinese remainder theorem and partial
summation, with the errors summed as before Lemma~\ref{sample}.
Omitted coincidences in products of reciprocal sums cost $o(1)$
since $\sum_{p\in C}p^{-2}=o(1)$. The limiting moments determine
the stated Poisson law and higher moments give uniform integrability.

We give details of the independence argument as it concerns the
test space, with no assumption of independence from $f$. Integer
translation preserves the limiting law. A finite collection of test
processes has entropy rate zero after quantisation at continuity
points of its marginals. Indeed, a word of any fixed length $L$
lies in one tile with probability tending to one. At fixed accuracy
such words have a supremum norm net of size $O(L^C)$, with $C$
depending on the complexity and accuracy. To see the net bound,
translate the path to $[L]$ and take triangular Mal'cev coordinates
adapted to the lattice. Coordinate degrees are bounded in terms of
the fixed filtration. In increasing order of coordinates, right
multiply by lattice paths with one integer-coefficient polynomial
coordinate to reduce the current coefficients modulo one. Earlier
coordinates are unchanged and later degrees increase by a bounded
amount depending on the fixed data. The resulting bounded coefficient
box has polynomial sensitivity in $L$, by applying the polynomial
group law to the right difference of two paths and using a
right-invariant metric. An inverse polynomial mesh and a finite
uniform net of Lipschitz observables suffice.

To encode a quantised word, give its net point and correct the
entries near the cuts. The expected fraction of corrected entries
tends to zero with the accuracy by stationarity and continuity at
the cuts. The entropy per letter of the corrections is bounded
by the binary entropy of this fraction plus the fraction times
the logarithm of the alphabet size. Let $L$ tend to infinity
before refining the accuracy. This proves the zero rate assertion.

Truncate the count vector to a finite alphabet. Its entropy rate
equals its one-letter entropy by independence over shifts. The
joint entropy rate with the quantised test process is the same
by subadditivity. For a finite stationary process the entropy rate
is the conditional entropy of the present given the whole past,
by the chain rule and decreasing conditional entropies. The test
past determines the entire test trajectory, since the conditional
entropy of its present is zero and one can iterate. The current
truncated count therefore retains its full entropy given the count
past and the entire test trajectory. Iteration gives independence.
Refine the finite partitions and pass to the generated factor.
The moment bounds justify the unbounded count polynomials used below.
\end{proof}

For a fixed finite list $\mathbf C$ of bands, choose the prime labels
independently with the indicated reciprocal weights. Write
$Q=\prod p_i$ and $T_{\mathbf C}g$ for the average of
$\prod_i\overline{\sigma_{p_i}}\,g(Qn)$, with the empty list giving
the identity. Joint spaces of integers and prime labels are formed
by taking the limiting inner product including the finite label
averages. Conditional averages in a label are orthogonal projections
there, since they are so before taking the limit.

\begin{lem}\label{joint}
For each $v>0$ the unaveraged map
$g\mapsto\prod_i\overline{\sigma_{p_i}}\,g(Qn)$ is an isometry
from $W_v$ into the joint space. Thus $T_{\mathbf C}$ is a
contraction on $W_v$ with values in $\HH$. For one band,
\begin{equation}\label{normS}
 \|S_C g\|_2^2=Z_C^{-1}\|g\|_2^2+\|T_Cg\|_2^2.
\end{equation}
\end{lem}
\begin{proof}
First work with bounded representatives of bounded position support.
Partition overlaps into disjoint cells and condition on the cell of
each label. Repeated primes have probability $o(1)$ and their
contribution tends to zero by the support bound. For distinct
labels substitute $l=Qn$. The factor multiplying $|g(l)|^2$ in
the integral is, for $j_D$ labels in cell $D$,
\begin{equation}\label{factorial}
 H_{\mathbf C}(l)=\prod_D\frac{(N_D(l))_{j_D}}{z_D^{j_D}},
 \qquad (x)_k=x(x-1)\cdots(x-k+1),
\end{equation}
with the empty product one. Its limiting mean is one, independently
of $g$, by Lemma~\ref{ind}. We also write $H_{\mathbf C}$ for the
mixture over cells. Expanding $\|S_Cg\|_2^2$, put $n=pl$ on the
diagonal and $n=pql$ for two distinct primes off the diagonal.
Adding the missing equal-prime terms in the second expression costs
$o(1)$. This gives \eqref{normS}. Extend by density.
\end{proof}

Lists can always be reordered. We can evaluate an inner average
first if it maps the space of inputs under consideration into a
positive-scale test space on which the outer operation acts.
For bounded representatives the identity follows by substitution.
A uniformly bounded approximation error tending to zero in $L^2$
still tends to zero in the joint norm by Cauchy--Schwarz with
\eqref{factorial}. For arbitrary inputs in such a space apply the
bounded case to approximants and use the contractions. We do not
assume boundedness of these maps on the full ambient space.

\subsection{Where an average can lie}
\begin{lem}\label{move}
For $C=(\alpha,\beta]$ we have
\begin{align}
 T_C W_v&\subset W_a &&(0<a<v-\beta),\label{down}\\
 T_C(W_v\ominus W_s)&\perp W_a
       &&(\beta<v<s,\ a>s-\alpha).\label{up}
\end{align}
\end{lem}
\begin{proof}
For \eqref{down}, a dilation of a test restricts to a test on the
smaller tiles except for crossings of relative cost
$O(B^{a+\beta-v})$. Approximate the prime average by an average of
$K$ independent samples. Its mean square error for a bounded generator
of bounded support is $O(1/K)$ and we can fix one realisation at each
$X$. Take the closure.

For \eqref{up} start with a bounded $g\in W_v\ominus W_s$ of
bounded support. Pair the average with a test on tiles at $a$.
Group by $J/p$ for tiles $J$ at $s$. The harmonic mass of $J/p$
is $(1+o(1))\mu(J)$ and its length is at most $1+B^{s-\alpha}$.
The intervals crossing the boundaries of the test tiles have
negligible total mass. On the others apply \eqref{direct}. The
mean restricted cube norm tends to zero by \eqref{sampletile} and
\eqref{null-e}. Let $\eps\downarrow0$. For a general vector take
bounded approximants in $W_v$ and subtract their $P_s$ projections.
\end{proof}

\subsection{A mixed inner product}
\begin{lem}\label{mixed}
Let $C=(c,c']$ and $D=(d,d']$ be disjoint bands. If
$w>mc'+d'$, $F\in W_w$ and $G\in W_v$ with $v>w-d$, then
\begin{equation}\label{mixed-e}
 \ip{P_w S_C F}{S_D G}=\ip{S_C F}{S_D G}
                       =\ip{T_D F}{T_C G}.
\end{equation}
\end{lem}
\begin{proof}
The last equality follows from $n=pql$ with $p\in C$ and $q\in D$.
For the first equality it suffices by \eqref{normS} to treat
generators of bounded support and modulus at most one.
On a bounded position interval containing the output support,
$|P_wS_C F|\le1$ by conditional expectation and Lemma~\ref{ind}.
Approximate it in $L^m$ to accuracy $\tau$ by a uniformly bounded
test $b$ at $w$ with bounded support. For $h=S_CF-b$ one has
\begin{equation}\label{smallh}
 \mathcal N_w(h)\ll_r\tau .
\end{equation}
Indeed truncate $S_CF$, apply $1-P_w$ and Lemma~\ref{null}, then
remove the truncation in $L^m$ by the count moment bounds.

We show that \eqref{sampletile} holds for this $h$ on the $w$-tiles
when the testing primes are $q\in D$. Expand the cube into copies of
$b$ and divisor terms. Fix the assigned primes from $C$ and let $l$
be the product of the distinct ones, so $l\le B^{mc'}$. Modulo $l$
the admissible vectors of the $r+1$ cube variables have density at
most $1/l$. Each prime imposes at least one equation with coefficient
one on the origin, and additional equations can only reduce the count.
On one admissible vector write the variables as that vector plus
$l$ times integer variables. Each divided vertex is now an integral
affine form. Within a $w$-tile its image under division by its prime
meets at most two input tiles. The integrand is therefore a polynomial
nilsequence of bounded complexity after boundedly many linear cuts.

The reindexed variables lie in a box of side comparable to $B^w/l$,
with the cube conditions included as linear cuts. All original
variables being divisible by $q$ is one residue grid since $q\nmid l$.
Apply Lemma~\ref{grid} on this box. The inequality $w>mc'+d'$
provides a uniform power gap. For fixed assignments the sum of
absolute comparison errors over admissible vectors in prime mean
is $o(1/l)$, after dividing by the original uncut volume. The cube
counts have the same normalising constant after rescaling, as
in \eqref{sampletile}. Finally $\sum 1/l=O_{C,r}(1)$ over assignments.
To see this group by the partition of the assigned vertices into
equal-prime classes and sum one reciprocal prime for each class.
This proves the sampling assertion for $h$.

By substitution the pairing $\ip{h}{S_DG}$ tests $h(q\,\cdot)$ on
the intervals $J/q$ against $G$. Boundary crossings cost $o(1)$
since $v>w-d$ and the mean of the restricted squares is bounded by
a constant times the limiting integral of $|h|^2N_D$. This integral
is bounded uniformly in $\tau$ by $|S_CF|\le N_C/z_C$ and the
moment bounds. On the remaining intervals apply \eqref{direct},
the sampling assertion and \eqref{smallh}. The absolute pairing
is at most $O(\eps)+O_\eps(\tau)$, with the fixed test $G$ and
bands allowed in the constants. The approximant $b$ enters the
grid error only before taking the limit in $X$. First let
$\tau\downarrow0$ and then $\eps\downarrow0$. By approximation of
$P_wS_CF$ this proves the first equality.
\end{proof}

\section{From return of a test to a maximum}\label{deduce}
We now specify the return statement needed for the proof.
Choose $\sigma_p=f(p)/|f(p)|$ if $f(p)\ne0$ and $\sigma_p=1$
otherwise. For fixed $0<b<1/10$ and a band $C=(\alpha,\beta]$
with $\alpha>1$ and $\beta-\alpha\le b$, put
\[
  B_C=P_{\beta+2b}S_C\big|_{W_b}.
\]
It is a contraction. By duality it suffices to test against
$W_{\beta+2b}$, where $T_C$ is a contraction. Moreover
\begin{equation}\label{bigraise}
 B_C W_{v-}\subset W_{(v+\alpha)-}\qquad (v>3b).
\end{equation}
Indeed, for $\beta+2b<t<v+\alpha$ test against
$W_{\beta+2b}\ominus W_t$ and use \eqref{up} with an exponent
strictly between $t-\alpha$ and $v$. For a wider band with
$\alpha>1$ take the weighted average of $B_D$ over a finite
partition into bands $D$ of width at most $b$, with weights
$Z_D/Z_C$. This defines an operator on $W_b$ for each partition.
On $W_{v-}$ for $v>3b$ the definition is independent
of the partition, since \eqref{bigraise} puts each piece of a
refinement inside the projection space of its parent of width
at most $b$. Indeed the exponent of the parent projection is
at most its lower endpoint plus $3b$. This proves
\eqref{bigraise} for wider bands as well.
For vectors $g$ of bounded position support put $\ell(g)=\ip{g}{f}$
by restricting $f$ to any interval containing the support.

\begin{prop}[Return for prescribed tests]\label{prescribed}
Assume $M_0>0$. Let $h\in W_{v-}$ have bounded position support,
where $v>5b$. For $A>1$ fixed and $E_R=(R,AR]$,
\begin{equation}\label{prescribed-e}
 \ell(B_{E_R}h)\longrightarrow\ell(h)
 \qquad (R\longrightarrow\infty).
\end{equation}
\end{prop}
We prove Proposition~\ref{prescribed} in
Sections~\ref{lift}--\ref{return}. Its importance here is that $h$
can be chosen to measure the original energy.

\begin{proof}[Proof of Theorem~\ref{moving} given Proposition~\ref{prescribed}]
If $M(k)=0$ then $e^+(\cdot,k)=0$ almost everywhere and
\eqref{ray} holds. Otherwise take a rational $s>0$ and an interval
$I$ with $s>\sup I+k$ and $E=E_s(I)>0$. These choices suffice in
\eqref{sup}, and $M_0>0$ follows. Choose a rational number $c$
and then $b>0$ with
\[
 \max(0,\sup I+k)<c<s,\qquad
 b<\min(1/10,c/4,s/10).
\]
We construct a vector $h$ representing a supporting functional of
the threshold average at $f$. Write $H=\lfloor B^s\rfloor$ and
$F_n=V_H(f;n)$. For a bounded input $z$ let $L_n(z)$ be the mixed
cube average on $n+[H]$ with $z$ at the origin vertex and $f$ at
all other vertices. Take $h$ to satisfy
\begin{equation}\label{dual}
 \ip{z}{h}=\avlim\sum_{u(n)\in I}\mu(n)\ind_{\{F_n>\tau\}}L_n(z).
\end{equation}
It is represented by a bounded array. Indeed collect the coefficients
of $z(l)$ and divide their conjugates by $\mu(l)$. Each coefficient
has modulus at most the sum over $a\in[H]$ of $\mu(l-a)$ times
the marginal probability of the origin vertex $a$ of a uniform
cube, with the position restriction on $l-a$. Thus the bound after
division is $1+o(1)$ and the limiting position support lies in $I$.
The choice on a threshold tie can simply be zero.

By \eqref{gcs}, $|L_n(z)|\le V_H(z;n)^{1/m}F_n^{1-1/m}$.
H\"older and Lemma~\ref{null} give $h\in W_{s-}$.
Also $L_n(f)=F_n$. The arithmetic--geometric mean inequality gives
$m\Re L_n(z)\le V_H(z;n)+(m-1)F_n$. On $F_n>\tau$ subtract
$mF_n$ and use $\Phi_\tau(V_H(z;n))\ge V_H(z;n)-\tau$.
On the other windows use nonnegativity. Thus
\begin{equation}\label{support}
 E_s(z;I)\ge E + m\Re\ip{z-f}{h}.
\end{equation}
Here and below $f$ in an inner product with a compactly supported
vector is restricted to that support.

Partition $E_R$ into bands $C=(\alpha,\beta]$ of width at most
$\eta<\min(b,s-c)$. For one such band take
\[
 J=I+[\alpha,\beta],\quad w=\beta+2b,\quad
 g=P_w(f\ind_J).
\]
Then $|g|\le1$ and by adjunction and \eqref{support},
\[
 E_s(T_Cg;I)\ge E+m\Re\big(\ell(B_Ch)-\ell(h)\big).
\]
We claim the comparison with constant one
\begin{equation}\label{lossless}
 E_s(T_Cg;I)\le E_{\beta+c}(g;J)
             = E_{\beta+c}(f;J).
\end{equation}
By convexity the energy of the prime average is at most the
average energy of the samples $g_X(p\,\cdot)$, with the phases
removed. This comparison holds before taking the limit in $X$.
Enlarge the domain of summation from $I$ to the entire range by
nonnegativity. Apply Lemma~\ref{sample} at $v=w$ with
$\Phi=\Phi_\tau$. This gives the energies of $g_X$ at lengths
$p\lfloor B^s\rfloor$. These all dominate $B^{\beta+c}$ by a
fixed power since $s+\alpha>\beta+c>w$. Shortening to
$\lfloor B^{\beta+c}\rfloor$ by Lemma~\ref{energy} gives the first
inequality in \eqref{lossless}. Starts outside $J$ that see the
support cost $o(1)$. Finally $f\ind_J-g\perp W_w$, so
Lemma~\ref{null} gives zero limiting mean of the untruncated
moment of the difference at exponent $\beta+c$. By the interval
triangle inequality, boundedness and the Lipschitz bound on
$\Phi_\tau$, this proves the equality.

For every $t\in C$, replacing $J$ by $I+t$ costs at most $\eta$.
On $I+t$ one has $u+k<\beta+c$. Taking a rational exponent strictly
between $\max(0,\sup I+t+k)$ and $\beta+c$ and using monotonicity,
we get
\[
 E_{\beta+c}(f;J)\le \eta+\int_{I+t} e^+(u,k)\,du .
\]
Average with $dt/t$ over the band and then over the partition.
Independence of the partition gives, after $\eta\downarrow0$,
\[
 E+m\Re\big(\ell(B_{E_R}h)-\ell(h)\big)\le
 \frac1{\log A}\int_R^{AR}\int_{I+t}e^+(u,k)\,du\,\frac{dt}{t}.
\]
Use Proposition~\ref{prescribed} and divide by $|I|$.
Translation by a point of $I$ changes the integral of a bounded
function against $\ind_{(R,AR]}(t)\,dt/t$ by $O_{I,A}(1/R)$.
Therefore
\[
 \frac E{|I|}\le\liminf_{R\to\infty}
     \frac1{\log A}\int_R^{AR} e^+(u,k)\,\frac{du}{u}.
\]
Taking the supremum in \eqref{sup} gives equality in the limit.
Since the deficit $M(k)-e^+(u,k)$ is nonnegative, the unweighted
average of this deficit tends to zero as well.

For the length $H(n)$, partition $(R,AR]$ into intervals $J$ of
width less than $\delta/4$. For sufficiently large fixed $R$
choose positive rational exponents satisfying
\[
 \sup J+k-\delta<s_1<\inf J+k,\qquad
 \sup J+k<s_2<\inf J+k+\delta.
\]
Use the varying-length comparison after Lemma~\ref{energy}. The
lower limit on $J$ is at least the integral of $e^+(u,k+\delta)$
there, and the upper limit is at most that of $e^+(u,k-\delta)$.
Sum, divide by $(A-1)R$ and use \eqref{ray}. Let $\delta\downarrow0$.
This proves the assertion at the continuity points and places the
two limits between $M(k)$ and $M(k-)$ at every jump.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{max}]
For fixed $R$ any positive rational exponent below $\theta R$
bounds the upper limit by $M$ after normalisation. For the lower
bound use any fixed $k$. On
\[
 J_R=(\max(R,\theta R-k+1),AR]
\]
when nonempty, use a rational exponent between $\theta R$ and
$\theta R+1$. The energy at this rational exponent dominates
$\int_{J_R} e^+(u,k)\,du$. The rest of the original interval has
nonnegative limiting energy. By \eqref{ray} the integral is
$M(k)|J_R|+o(R)$, since the total deficit on $(R,AR]$ is $o(R)$.
Take $R\to\infty$, then $k\to-\infty$. The ratio of lengths gives
both bounds. The example in Section~\ref{example} gives sharpness.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{law}]
The mass of $(R,AR]$ tends to $(A-1)R$ at fixed $R$. By
Theorem~\ref{max} every piecewise linear test on $[0,1]$ has a
limit of its expectations in the indicated order, since it is a
linear combination of $1$ and the functions $\Phi_\tau$. Uniform
approximation gives a positive linear functional on continuous
functions taking value one at $1$. Its representing probability
measure $\pi$ is unique and independent of $A$ and $\theta$.

We prove \eqref{agreement} by an estimate we will also use for
Corollary~\ref{adaptive}.
The rest of the argument uses only the first moment, so take
$\tau=0$. Fix a bounded position interval $I$. Let $l,L_0,L_1,H$
be lengths depending on $X$, all at most $B^{O(1)}$, with
$l=o(L_0)$, $L_0\le L_1$ and $L_1=o(H)$. Put $W(n)=V_l(f;n)$.
Then
\begin{align}
 &\sum_{u(n)\in I}\mu(n)
    \sup_{\substack{L_0\le|J|\le L_1\\
                     \operatorname{dist}(n,J)\le |J|}}
             |V(f;J)-W(n)|^2 \notag\\
 &\hspace{12mm}\le C_r\sum_{u(n)\in I}\mu(n)
             \big(W(n)-V_H(f;n)\big)+o(1).
 \label{averaged-osc}
\end{align}
Indeed apply Proposition~\ref{osc} on each interval $n+[H]$.
For its points at distance greater than $2L_1$ from the ends,
all intervals in the supremum at that point are contained in
$n+[H]$. The omitted proportion is $O(L_1/H)$. Average and use
the uniform translation bound of Section~\ref{smooth} on both
sides, including on the entire bounded supremum. This proves
\eqref{averaged-osc} without counting the possible lengths.

Take $l=\lfloor B^{s/2}\rfloor$, $L_0=\lfloor B^s\rfloor$,
$L_1=\lfloor B^R\rfloor$ and $H=\lfloor B^{R+1}\rfloor$
on $(R,AR]$ for fixed sufficiently large $R$. The normalised
upper limit of the mean of $W$ is at most $M_0$. The mean of
$V_H$ tends to $M_0$ in the two limits by the proof of
Theorem~\ref{max}. Indeed replacing $R$ by $R+1$ only in the
length exponent deletes at most one more unit of position in the
lower bound. It follows that the supremum in
\eqref{averaged-osc} tends to zero in mean. Since $n+[L_1]$
is an allowed interval, replacing $W(n)$ by $V_{L_1}(f;n)$ costs
at most a factor four. This proves \eqref{agreement}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{adaptive}]
Keep $l,L_0,W$ as in the preceding proof. Partition $(R,AR]$
into intervals $I$ of width at most one. On each, with
$\beta=\sup I$, take
$L_1=\lfloor B^{\beta-K}\rfloor$ and
$H=\lfloor B^{\beta+1-K}\rfloor$ in \eqref{averaged-osc}.
This $L_1$ includes all the required lengths. For fixed $R$
large enough the lower limit of the integral of $V_H$ on $I$ is
at least $\int_I e^+(u,2-K)\,du$, since $u+2-K\ge\beta+1-K$.
Indeed compare to a decreasing sequence of rational exponents
strictly above $\beta+1-K$ and tending to it. The associated
densities increase to a function at least $e^+(u,2-K)$ on $I$.
Apply monotone convergence.

Summing \eqref{averaged-osc} at fixed $R$, dividing by $(A-1)R$
and then using Theorem~\ref{moving} gives the stated bound with
$W(n)$ as reference. Its mean square distance to the reference
in \eqref{adapt-e} tends to zero by the preceding proof.
\end{proof}

\section{Lifts and the common spectral complement}\label{lift}
We turn to Proposition~\ref{prescribed}.
Here $b$ and the exponent $v>5b$ of the prescribed test are fixed.
The lift construction and the return on each family of lifts follow
\cite[Sections 5--7]{CS}. We isolate the extra commutation and the
passage to arbitrary tests in Lemma~\ref{both} and the end of
Section~\ref{return}.

\subsection{How multiplicativity enters}
For a band $C$ write
\[
 d(C)=\avlim\sum_{p\in C}\frac{1-|f_X(p)|}{p}.
\]
The following observation allows $f_X$ to vary and to vanish on
some primes.
\begin{lem}\label{mult}
If $M_0>0$, then every disjoint family of bands has
$\sum_C d(C)\ll_f 1$, with a bound independent of the family.
For a bounded array $g$ of support in a fixed bounded position
interval and a fixed band $C$,
\begin{equation}\label{bessel-e}
 \ell(T_Cg)-\ell(g)
 =\avlim\sum_n\mu(n)g_X(n)\overline{f_X(n)}
                 (N_C(n)/z_C-1)+O_g(d(C)/Z_C).
\end{equation}
In this formula $T_C$ is read on bounded representatives. The error
constant is independent of the endpoints of $C$. In particular the
left side tends to zero on any sequence of disjoint bands with
$Z_C$ bounded below.
\end{lem}
\begin{proof}
Choose an interval $I$ and $s$ with $\mathcal D_s(f;I)>0$.
The normalised mean of $|f_X|$ on $I$ has positive ultralimit,
since we can keep only the origin factor in absolute value and
translate the start by its offset in $[H]$, where $H=\lfloor B^s\rfloor$.
For fixed $L>0$ put
\[
 Y(n)=\sum_{\substack{p\le B^L\\p\parallel n}}(1-|f_X(p)|),
 \qquad D=\sum_{p\le B^L}(1-|f_X(p)|)(p^{-1}-p^{-2}).
\]
Here $p\parallel n$ means exact divisibility to exponent one.
The mean of $Y$ is $D+X^{-1+o(1)}$ and its variance is at most
$D+o(1)$ by counting residue conditions in pairs. Since
$|f_X(n)|\le \exp(-Y(n))$, Chebyshev gives a bound for the
ultralimit of $D$ independent of $L$. This proves the first assertion
by considering finite subfamilies.

In $\ell(T_Cg)$ replace $\sigma_p f_X(n)$ by $f_X(pn)$ inside
the conjugation. When $p\nmid n$ the cost per term is at most
$1-|f_X(p)|$. The integral of the exceptional terms is negligible
because $\sum_{p\in C}p^{-2}=o(1)$ and the support for each prime
has the original fixed length. Substitution gives \eqref{bessel-e}.
The centred counts there are orthogonal on the support of $g$
by Lemma~\ref{ind}, with squared norms equal to the support interval
length divided by $Z_C$. Apply Bessel's inequality and the first
assertion.
\end{proof}

\subsection{A point of the small prime average}
On $W_b$ let $U_D=P_b S_D|_{W_b}$ for any band $D$, so that
$U_D^*=P_b T_D|_{W_b}$. Both maps are contractions. For
$D=(d,d']$ one has
\begin{equation}\label{smallraise}
 U_D W_{a-}\subset W_{(a+d)-}\quad(a>b)
 \qquad\text{if }d'<b .
\end{equation}
This follows by testing against $W_b\ominus W_t$ for $b<t<a+d$
and using \eqref{up}. Call a band small if $d'<b/(100m)$.
For such bands the important equality is
\begin{equation}\label{eqnorm}
 \|U_D g\|_2^2=\|T_D g\|_2^2 \qquad(g\in W_b).
\end{equation}
In fact, partition $D$ into $l$ pieces of equal limiting reciprocal
mass. Cross terms for two different pieces $C,E$ match by
\eqref{mixed-e} with both test exponents $b$,
since $\ip{U_Cg}{U_Eg}=\ip{T_Eg}{T_Cg}$ and the sum includes both
orders. The difference of the two squared norms on the diagonal
is bounded in modulus by $\|g\|_2^2/l$ after averaging. Send
$l\to\infty$.

Work in a separable closed subspace $\KK$ of $W_b$ containing
the prescribed $h$, the vectors $P_{v-}(f\ind_I)$ for bounded
intervals $I$, and stable under position cutoffs, $P_t$ for
$t>b$, $U_D$ and $U_D^*$ for all bands. Such a space is obtained
by repeated closure of countable dense sets. Indeed the images of
each fixed vector under the family of nested projections are
separable, since the squared distance between two images is the
difference of the corresponding squared norms in absolute value.
Position cutoffs vary strongly continuously, and $U_D$ varies in
operator norm as the endpoints vary within the open range of bands,
by additivity of $Z_D U_D$ and contraction. The same applies to
adjoints. In what follows intersections with $\KK$ are understood
when using these restricted operators.

Split each sufficiently small dyadic interval
$D_i=(2^{-i-1},2^{-i}]$ repeatedly in half. For almost every $y$
there are strong limits on $\KK$ along a common subsequence of
levels, for the cells $D$ containing $y$,
\begin{equation}\label{point}
 U_D\to U_y,\qquad U_D^*\to U_y^* .
\end{equation}
To verify this, apply the step functions of $y$ to one vector.
They form a bounded $L^2(dy/y;\KK)$ martingale by additivity.
Orthogonality of its differences gives $L^2$ convergence. Take a
subsequence giving pointwise convergence on a countable dense
set for both operators, then use contraction. The limits are
adjoints by pairing and the normalised averages over $D_i$ give
the initial operators. We call such $y$ regular and use just the
union of these small dyadic intervals.

Fix a regular $y$ and put $U=U_y$, $L_y=U^*U$.
From \eqref{down} and \eqref{smallraise}, taking strict margins
before the limit, we have
\begin{equation}\label{moves}
 U W_{a-}\subset W_{(a+y)-}\quad(a>b),\qquad
 U^* W_{a-}\subset W_{(a-y)-}\quad(a>b+y).
\end{equation}
The shifts of position support are exactly by $y$ and $-y$,
in the sense of containment in those translates. Hence $L_y$
preserves the position cutoffs and $W_{a-}$ for $a>b$ and commutes
with their projections by self-adjointness.
On $W_{a-}$ for $a>b+y$ we also have $L_y=UU^*$. Indeed
$T_Dg\in W_b$ for $g$ there and cells $D$ close enough to $y$.
Polarise \eqref{eqnorm} against any $z\in\KK$ and use
\[
 \ip{U_Dg}{U_Dz}=\ip{T_Dg}{T_Dz}=\ip{U_D^*g}{U_D^*z}.
\]
Apply \eqref{point}. In particular $L_y Ug=U L_yg$ on $W_{a-}$
for every $a>b$, by applying the preceding identity to $Ug$.
By polynomial approximation and strong limits this commutation
also holds for spectral projections of $L_y$.

\subsection{High spectral vectors}
Write $Q_y=\ind_{[3/4,1]}(L_y)$. We will use the following facts.
\begin{lem}\label{high}
For any fixed position interval $I$, the vector
$g=P_{v-}(f\ind_I)$ is a norm limit of $Q_y g$ along a sequence
of regular $y\downarrow0$. Each vector $z=Q_y z\in W_{v-}\cap\KK$
supported on $I$ starts a sequence with
\begin{equation}\label{coherent}
 z_0=z,\quad z_j\in W_{(v+jy)-}\cap\KK,\quad
 \supp_u z_j\subset I+jy,\quad U^*z_{j+1}=z_j,\quad
 \|z_j\|_2^2\le C(4/3)^j .
\end{equation}
\end{lem}
\begin{proof}
We have $\ell(g)=\|g\|_2^2$, and $|g|\le1$.
By Lemma~\ref{mult}, $\ell(T_{D_i}g)\to\|g\|_2^2$.
Restricting to $I$ in the pairing costs $O(2^{-i/2}\|g\|_2)$
by the support bound. By \eqref{down},
$T_{D_i}g\in W_{v-2^{1-i}}$ for large $i$. Since
$P_{v-2^{1-i}}(f\ind_I)\to g$, it follows that
$\ip{T_{D_i}g}{g}\to\|g\|_2^2$. Thus $U_{D_i}g\to g$ by
adjunction and contraction. Choose regular $y_i\in D_i$ with
$\|U_{y_i}g\|_2\to\|g\|_2$ using the averages of \eqref{point}.
The estimate
\[
 \tfrac14\|(1-Q_{y_i})g\|_2^2
       \le \ip{(1-L_{y_i})g}{g}
\]
gives the first conclusion. For the second set
$z_j=U^jL_y^{-j}z$, taking the inverse on $Q_y\KK$.
Commutation on the indicated spaces gives
$U^*z_{j+1}=z_j$ and
$\|z_j\|_2^2=\ip{L_y^{-j}z}{z}\le(4/3)^j\|z\|_2^2$.
The remaining properties follow from \eqref{moves}.
\end{proof}

We call any sequence satisfying \eqref{coherent} a lift, allowing
the initial exponent and interval to vary with the sequence, with
initial exponent always strictly greater than $5b$.

\subsection{Two directions of commutation}
\begin{lem}\label{both}
For $C=(\alpha,\beta]$ with $\alpha>1$ and regular $y$,
$B_C$ commutes with $U_y$ and $U_y^*$ on $W_{a-}\cap\KK$
for $a>5b$. It commutes there with $Q_y$ and takes lifts to lifts.
For any two bands $C,E$ above one,
\begin{equation}\label{commute}
 T_E B_C F=B_C T_E F
\end{equation}
when $F\in W_t$ and $t$ is sufficiently large in terms of the bands
and $b$.
\end{lem}
\begin{proof}
First suppose $\beta-\alpha\le b$, put $w=\beta+2b$ and take
a small cell $D$ shrinking to $y$. For $h\in W_{a-}$ and $g\in W_w$,
\begin{align*}
 \ip{T_D B_C h}{g}
 &=\ip{S_C h}{P_w S_D g}\\
 &=\ip{T_D h}{T_C g}
 =\ip{B_C T_D h}{g}.
\end{align*}
Here \eqref{mixed-e} applies with the divided test $g$ on $W_w$,
since $m\sup D+\beta<w$ and $w-\alpha\le3b<a$.
Both outputs lie in $W_w$ by \eqref{bigraise}, \eqref{down}
and the definition of $B_C$. In particular $T_D h\in W_b$.

For the other direction, test against $g\in W_{\beta+3b}$.
Both $U_D B_C h$ and $B_C U_D h$ belong to this space by
\eqref{bigraise} and \eqref{smallraise}. Now $T_D g\in W_w$ and
$T_C g\in W_b$, so the two pairings equal, respectively,
\[
 \ip{h}{T_C T_Dg}\quad\text{and}\quad\ip{h}{T_D T_Cg}.
\]
These agree by exchange of labels. On $\KK$ pass to \eqref{point},
noting $B_C=P_w U_C$ there. This yields both commutations.
Applying the one for $U_y^*$ after the one for $U_y$ gives
commutation with $L_y$ since the latter step increases the exponent.
Because $L_y$ preserves the space in question, spectral approximation
gives the assertion for $Q_y$. Applying the commutation with $U_y^*$
to level $j+1$ of a lift gives another lift by \eqref{bigraise}
and contraction. Finite weighted sums handle wider bands.
In particular $U_y^*h\in W_{(a-y)-}$ and $a-y>3b$, so the wide
band operator applied after $U_y^*$ is independent of the partition.

For \eqref{commute} begin with disjoint narrow bands. Choose
$w>m\beta+\sup E+2$ and $t>w+\sup E+2$. Both outputs belong to
$W_w$. For $g\in W_w$,
\[
 \ip{T_E B_C F}{g}=\ip{P_wS_C F}{S_E g}
                 =\ip{T_E F}{T_C g}=\ip{B_C T_E F}{g}.
\]
Here $B_CF=P_w S_C F$ by \eqref{bigraise} and nested projections.
The middle step uses \eqref{mixed-e} with the first input restricted
to $W_w$. The choices work for all subbands. Subdivide overlapping
bands by a common partition into narrow pieces. Coincident pieces
$D$ give an error bounded by
$2\|F\|_2\sum_D Z_D^2/(Z_C Z_E)$ by contraction.
This tends to zero with the mesh.
\end{proof}

\section{Returning identities to the original length}\label{back}
Fix one regular $y$. In this section and the next all lifts use
that $y$. The key difficulty is that $T_C$ may take a vector out
of all positive-scale test spaces. The argument of
\cite[Section 6]{CS} proves identities where the exponents are
large enough to permit changes of order and brings them back by a
binomial transform. We include the details for complex phases.

Consider sequences
\begin{equation}\label{products}
 g_j=\sum_i T_{\mathbf C_i} z_{i,j}
\end{equation}
with finitely many lifts $(z_{i,j})$ and fixed finite lists of
bands above one. The list may be empty. For any prescribed $t>b$
all $g_j$ from some point on lie in $W_t\cap\KK$. Indeed the
exponents grow by $y$ at every step. For large $j$ every
intermediate average in the fixed lists remains in $W_b$ by
\eqref{down}, hence agrees there with the compression $U_C^*$.

\begin{lem}[Backward uniqueness]\label{backward}
A finite sum of pairings $\ip{g_j}{h_j}$ of sequences of the form
\eqref{products} that vanishes for all sufficiently large $j$
also vanishes at $j=0$.
\end{lem}
\begin{proof}
Use a finite orthogonal direct sum and consider one pairing.
Choose $J$ sufficiently large that the pairing vanishes and the
outputs are in $W_{b+2y}$ for $j\ge J$. For a cell $D$ shrinking
to $y$ as in \eqref{point}, sample $j$ independent labels in $D$.
Let $X_j,Y_j$ be the joint isometric images of $g_j,h_j$ under
multiplication by these primes with their conjugated phases. Thus
\[
 \ip{X_j}{Y_j}=0,\qquad
 \|X_j\|_2^2+\|Y_j\|_2^2\le C(4/3)^j\qquad (j\ge J)
\]
by Lemma~\ref{joint} and \eqref{coherent}.
Write $P_i'$ for averaging the $i$th label, keeping the origin
and all other labels fixed. These commuting orthogonal projections
are defined before the limit in $X$. Ignore an extra label when
identifying a vector with its copy in a larger joint space.

For each fixed $j\ge J$, as the cell shrinks,
\begin{equation}\label{deletion}
 \|P_{j+1}'X_{j+1}-X_j\|_2\to0,\qquad
 P_1'\cdots P_j'X_j\to g_0.
\end{equation}
For the first assertion the norm equals
$\|T_Dg_{j+1}-g_j\|_2$ by joint isometry since both are in $W_b$
for sufficiently small cells. In each list average the new label
first. For each fixed $l\ge1$ we have
$T_D z_{i,l}\to z_{i,l-1}$ in $W_b$ by
\eqref{down}, \eqref{point} and \eqref{coherent}. This gives the
first assertion. For the second, applying all averages gives the
list with $j$ added labels in $D$. Take these labels first, one
at a time. The total error after replacing the corresponding
averages by the preceding terms of the lifts is bounded by
\[
 \sum_i\sum_{l=1}^j\|T_D z_{i,l}-z_{i,l-1}\|_2=o(1).
\]
Indeed at each replacement the remaining list acts contractively
on $W_b$. This uses the joint list and never applies an operator to
$g_0$ itself. The same proof works for $Y_j$.

For $S\subseteq[j]$ take the mutually orthogonal projections
\[
 H_S=\prod_{i\in S}(1-P_i')\prod_{i\notin S}P_i'.
\]
They sum to the identity. By symmetry of the labels,
$\ip{H_S X_j}{H_S Y_j}$ and the corresponding squared norms depend
on $S$ only through $l=|S|$. Extract a common subsequence of cells
on which these scalars converge for all $j,l$. The limits depend
only on $l$ for $j\ge\max(J,l)$, by the first assertion of
\eqref{deletion} applied to sets omitting the new label. Write
$w_l,a_l,b_l$ for the limits of the pairing and the two squared
norms. By the second assertion $w_0=\ip{g_0}{h_0}$. We have
\[
 \sum_{l=0}^j\binom jl w_l=0,\qquad
 \sum_{l=0}^j\binom jl(a_l+b_l)\le C(4/3)^j,\qquad
 2|w_l|\le a_l+b_l \qquad (j\ge J).
\]
Taking $j=2l$ and using $\binom{2l}l\ge2^l$ shows
$w_l=O((8/9)^l)$. A null sequence whose binomial transform
vanishes from $J$ on must be zero. For $J=0$ this is triangularity.
For $J>0$ the transform of $w_l+w_{l+1}$ vanishes from $J-1$
on by Pascal's rule. Induction gives $w_l=-w_{l+1}$ and decay
gives zero. This proves the lemma.
\end{proof}

\subsection{The operators on initial terms}
Let $\FF$ be the span of the initial terms in \eqref{products}.
For a band $C$ above one, define on expressions
\begin{equation}\label{formal}
 \mathsf T_C g_0=\sum_i T_{C,\mathbf C_i}z_{i,0},\qquad
 \mathsf B_C g_0=\sum_i T_{\mathbf C_i}B_C z_{i,0}.
\end{equation}

\begin{lem}\label{formal-adj}
These formulas give well-defined commuting operators on $\FF$,
with $\mathsf T_C$ and $\mathsf B_C$ adjoint contractions. Every
$\mathsf T$ commutes with every $\mathsf B$.
\end{lem}
\begin{proof}
The new expressions are again of the prescribed form, by
Lemma~\ref{both}. At sufficiently high levels they equal $T_Cg_j$
and $B_Cg_j$, respectively. For the second equality use
\eqref{commute} as many times as needed, taking $j$ large enough
for each intermediate exponent. With any second expression $h_j$,
at these levels
\[
 \ip{T_Cg_j}{h_j}=\ip{g_j}{B_Ch_j},
\]
since $g_j$ lies in every projection space used for $B_C$.
Apply Lemma~\ref{backward} to the difference to obtain adjunction
at level zero. An expression for zero is now taken by either
operator to a vector orthogonal to the entire span, including
itself. This proves well-definedness. The $\mathsf T$ operators
commute by symmetry of lists, so their adjoints commute. The two
types commute directly by \eqref{formal}.

Put $D=\mathsf B_C\mathsf T_C$. On a fixed expression for $g_0$,
\[
 \|D^l g_0\|_2\le\sum_i\|z_{i,0}\|_2\qquad(l\ge1)
\]
by adding $l$ labels and applying $B_C^l$ to the initial terms.
Symmetry of $D$ and repeated Cauchy--Schwarz give
\[
 \|Dg_0\|_2\le
 \|g_0\|_2^{1-2^{-j}}\|D^{2^j}g_0\|_2^{2^{-j}} .
\]
Let $j$ tend to infinity. Then $\|Dg_0\|_2\le\|g_0\|_2$, hence
$\|\mathsf T_Cg_0\|_2^2=\ip{Dg_0}{g_0}\le\|g_0\|_2^2$.
Adjunction gives the other contraction.
\end{proof}

\section{A bounded functional and the prescribed test}\label{return}
Take any sequence $R\to\infty$ on which the bands $E_R=(R,AR]$
are disjoint. Since every sequence tending to infinity contains
such a subsequence, it suffices to prove the return on each
disjoint sequence. Keep the notation $\FF$ for one regular $y$.

\begin{lem}\label{spread}
For $g\in\FF$ we have
\[
 \|\mathsf T_{E_R}g\|_2^2\ll_{g,A}R^{-1},
 \qquad \ell(\mathsf T_{E_R}g)\longrightarrow\ell(g).
\]
\end{lem}
\begin{proof}
Consider one term $g=T_{\mathbf C}z$ with $z$ supported on $I$.
For fixed origin and all labels except the new one, its exponent
must belong to an interval of length $|I|$ in $(R,AR]$. The
probability of this is $O_A((1+|I|)/R)$ by Mertens' theorem,
uniformly in the location by a mesh of width one for each fixed $R$.
Cauchy--Schwarz in that label and joint isometry give
\begin{equation}\label{spread-e}
 \|T_{E_R,\mathbf C}z\|_2^2
       \ll_A (1+|I|)\|z\|_2^2/R .
\end{equation}
This holds for any $z\in W_b$ on $I$ by approximation.

For a bounded representative of $z$, apply
Lemma~\ref{mult} to the actual bounded array $T_{\mathbf C}z$.
It has support in a fixed bounded interval and the extra label can
be averaged last. This gives the second assertion in the bounded
case. Approximate a general $z$ by bounded vectors of $W_b$ on the
same support. They need not be liftable. The output support lies
in an interval of length $(A-1)R+O_{I,\mathbf C}(1)$. Thus
\eqref{spread-e} compensates for its growth when applying
Cauchy--Schwarz against $f$. Sum the finitely many terms.
\end{proof}

Use any free ultralimit in this new sequence of $R$ to put
\[
 \ip{g}{h}_{\#}
   =\lim_{R\to\mathcal V}(A-1)R
                  \ip{\mathsf T_{E_R}g}{\mathsf T_{E_R}h}.
\]
It is finite by Lemma~\ref{spread}. By Lemma~\ref{formal-adj}
the operators are still adjoint contractions in the Hilbert space
obtained by quotient and completion, since all commute with the
operator in both slots. The position support of
$\mathsf T_{E_R}g$ for a finite sum lies in a single interval of
length $(A-1)R+O_g(1)$. Hence by Cauchy--Schwarz and
Lemma~\ref{spread}, $|\ell(g)|\le\|g\|_{\#}$.

Let $\xi$ represent $\ell$ in this Hilbert space. The second
assertion of Lemma~\ref{spread} and density give
$\mathsf B_{E_R}\xi\rightharpoonup\xi$ along the original
disjoint sequence. Pairing with $\xi$ and using contraction yields
$\mathsf T_{E_R}\xi\to\xi$ strongly, since
\[
 \|\mathsf T_{E_R}\xi-\xi\|_{\#}^2\le
 2\|\xi\|_{\#}^2-2\Re\ip{\xi}{\mathsf B_{E_R}\xi}_{\#}.
\]
It follows that for each initial term $z$ of a lift
\begin{equation}\label{highreturn}
 \ell(B_{E_R}z)=\ip{z}{\mathsf T_{E_R}\xi}_{\#}
       \longrightarrow\ell(z).
\end{equation}

\begin{proof}[Completion of the proof of Proposition~\ref{prescribed}]
Fix the support interval $I$ of $h$. In $W_{v-}\cap\KK$ on $I$
take the closed span $V_I$ of the ranges of all the $Q_y$ restricted
to this space, for the regular $y$ under consideration. These
projections preserve the space. By Lemma~\ref{high} and
\eqref{highreturn}, return holds on their algebraic span. Although
the auxiliary Hilbert space was constructed separately for each
$y$, the two sides of \eqref{highreturn} involve only the original
test, the given band and the original functional. The extension to
$V_I$ follows from the uniform estimate
\[
 |\ell(B_{E_R}z)|\le (|I|+b)^{1/2}\|z\|_2 .
\]
Indeed each piece of width at most $b$ is a contraction and enlarges
the support interval by at most $b$ in length. Average the bounds.

For $z$ in the orthogonal complement of $V_I$ in the given space,
$Q_yz=0$ for every regular $y$. Thus $\ell(z)=0$ since
$P_{v-}(f\ind_I)\in V_I$ by Lemma~\ref{high}. For each band
$C=(\alpha,\beta]$ of width at most $b$ above one put
$J=I+[\alpha,\beta]$. By Lemma~\ref{both}, $Q_yB_Cz=0$ for
every regular $y$. By \eqref{bigraise}, $B_Cz$ belongs to
$W_{v-}\cap\KK$ on $J$. Apply Lemma~\ref{high} now on $J$ to see
that $\ell(B_Cz)=0$. This is an exact zero for every piece,
so no uniform choice of a small exponent for the different output
intervals is needed. This proves \eqref{prescribed-e} on the
complement and finishes the proof.
\end{proof}

\section{What the comparison gives for Liouville}\label{scope}
We explain two consequences concerning the order of the limits.
Write $\lambda(n)=(-1)^{\Omega(n)}$, where prime factors are
counted with multiplicity. We return to $f_X=\lambda$.

\begin{cor}\label{beyond}
Suppose for the chosen order $r$ that
\begin{equation}\label{short}
 \frac1Y\sum_{Y\le x<2Y}\|\lambda\|_{U^r(x+[H])}\longrightarrow0
 \quad\text{if}\quad
 \log\log Y=o(\log H),\quad \log H=o(\log Y)
\end{equation}
along every sequence of positive integers $Y,H\to\infty$ in this
range. For $B=\log X$, every fixed $s>0$ and bounded interval $I$,
\[
 \sum_{J\ \mathrm{at}\ s,\ J\subset\{n:\,u(n)\in I\}}
                  \mu(J)\|\lambda\|_{U^r(J)}^m\longrightarrow0 .
\]
\end{cor}
\begin{proof}
First we show that $M_0=0$ on every subsequence as in
Section~\ref{intro}. Otherwise Theorem~\ref{max} at $\tau=0$ gives
a fixed positive lower bound for the normalised energy on $(R,2R]$
at exponent $R$, for arbitrarily large integers $R$ and then
arbitrarily large $X$. Choose a diagonal sequence with
$R\log\log X=o(\sqrt{\log X})$ and let $H=\lfloor B^R\rfloor$.
Split the starts into dyadic intervals, enlarging the two end
pieces to full intervals at negligible relative cost.
At least one $[Y,2Y)$ has a positive proportion of starts with
$\|\lambda\|_{U^r(n+[H])}$ bounded below, since the norm lies in
$[0,1]$ and $1/n$ varies by a factor at most two there.
But $\log Y\sim\log X$ and $\log H\sim R\log\log X$,
contradicting \eqref{short}.

For each fixed $s>0$ the sliding mean of $V_{\lfloor B^s\rfloor}$
therefore vanishes, by comparison with a smaller rational exponent.
For a tile of length $L=\lfloor B^s\rfloor$, shifting the start by
at most $\eta L$ changes the moment by $O_r(\eta+1/L)$ by counting
boundary cubes. If a positive fraction of the harmonic mass were
on tiles with norm bounded below, the same would hold for sliding
starts on a fixed enlargement of $I$, by choosing $\eta>0$
sufficiently small. This proves the claim, since any failure of the
ordinary limit could be retained before the diagonal selection.
\end{proof}

Corollary~\ref{beyond} recovers the implication in
\cite[Proposition 1.3]{CS}. We have made no use of the proposed
proof of its hypothesis. For the four-site Liouville problem, one
has exactly
\[
 \lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2)
       =\prod_{i=0}^3\lambda(3n+i).
\]
In any passage to four consecutive signs the restriction to origins
divisible by three must therefore be retained. The change of length
is one part of such an argument.

\subsect{Why a slower window still matters}
Suppose we want a local conclusion on $(X/\omega,X]$ for all
$\omega\to\infty$. With $B=\omega$ and
$\log\omega=o(\log\log X)$, the lengths $B^R$ for each fixed $R$
are below the range in \eqref{short}. The maximum principle does
not allow us to move the $R$ limit inside the sequence limit.

One can test this inference even on a decreasing family of scalar
profiles satisfying the maximum identities. Let $L_X=\log\log X$
and let $F$ be a continuous nonincreasing function on $[0,\infty)$
equal to one up to $1/4$ and zero from $1$ on. Give length $H$
at real logarithmic displacement $x=\log(n/X)$ the value
\[
 F\left(\frac{\log(1+|x|+\log H)}{\log L_X}\right).
\]
It vanishes for $\log H\ge L_X$. For each base $B$ pass to a
subsequence with $\log\log B/\log L_X\to a\in[0,\infty]$.
For every fixed $s>0$ and bounded $u=x/\log B$ the limit is
$F(a)$, with $F(\infty)=0$. Taking the positive part after subtracting
any fixed threshold gives the constant $(F(a)-\tau)_+$ in the
limit. Both maximum identities hold, while the untruncated value
for slowly growing bases can be one. These scalars
test only the order of the limits. They do not model the
multiplicative identities.

For Liouville, Vojdanovski \cite[Theorem A.1]{VV} supplies
the additional information directly, using Dirichlet GRH.
He obtains the mean estimate in \eqref{short} at every
$H\to\infty$ with $H\le Y$ and fixed $r\ge2$.
Changing the convention for the first point of the block shifts
the range of starts by one. For $r=1$ the same conclusion follows
from the constant test in his nilsequence estimate.
His Theorem~1 also treats the four forms above in the ordinary
mean. The comparison proved here concerns general multiplicative
functions, including cases with a nonzero limiting moment.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) was used for mathematical exploration, the
development and writing of the arguments, source checks, internal
review and preparation of the files. The proofs in this paper are
written arguments. No formal verification of the maximum principle
or independent human review is claimed.

\end{document}